\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{124766}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\theoremstyle{plain}

\hypersetup{pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1, December 19, 2026}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\openpre}[2]{\href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/#1/paper.pdf}{#2}}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 19, 2026\\[3pt]\small Working paper, v1}
\newcommand{\disclosure}{%
  \paragraph*{Author's note.}
  OpenAI Codex developed the arguments and drafted the manuscript at the author's direction.
  Separate Codex reviewers checked the local proofs. This working paper has not undergone
  human peer review. The cited preprint theorems are used as stated, without an
  independent audit of their proofs. This version is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\hypersetup{pdftitle={Approximating the swap operator in relative rank}}
\title{\bfseries Approximating the swap operator in relative rank}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\E}{\mathbb E}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\1}{\mathbf 1}
\begin{document}
\maketitle

\begin{abstract}
How many Kronecker products suffice to exchange two $2^m$-dimensional
systems exactly on a subspace of relative dimension at least $1-2^{-b}$?
Assuming the Euclidean prices and integral fermion identity of OpenAI,
we obtain $(1+o(1))\sqrt{4mb-b^2}$ for the base-two logarithm of the minimum
whenever $b/\log m\to\infty$ and $b\le 2m$. The lower estimate holds
in Zariski closure. The upper construction uses integer factors.
We vary the aspect ratio in a four-terminal placement and the coefficient
extracted from a fermionic crossing identity. For $0<b\le\sqrt m$ the
latter gives a squared log width at most $4mb+6m\log_2m+O(m)$.
At a fixed small error fraction we identify a loss already present in
the cumulative state counts. Whether the actual ranks incur this loss
remains unresolved.
\end{abstract}

\section{Agreement on a subspace}

Let $k$ be a field, $m\ge1$ an integer and $d=2^m$. The swap $S$ on
$k^d\otimes k^d$ sends $x\otimes y$ to $y\otimes x$. Each laboratory can
apply a separate linear map to its system. We allow a sum of $r$ products
of such maps,
\[
 P=\sum_{\ell=1}^r A_\ell\otimes B_\ell,\qquad A_\ell,B_\ell\in k^{d\times d}.
\]
Write $R(m,b)$ for the least $r\ge0$ with $\rk(S-P)\le 2^{2m-b}$,
where $0\le b\le 2m$ is real. We suppress $k$ in the notation.
By rank-nullity this asks for agreement on a subspace of codimension
at most $d^2 2^{-b}$. The subspace need not be spanned by coordinate
vectors. No bound is imposed on entries or norms, and there are no
additional tensor factors.

At one extreme $S$ itself requires $d^2$ products, as the flattening below
shows. At $b=1$ a single product $\Id\otimes\Id$ suffices. Each unordered
pair of distinct basis indices contributes one to the rank of
$S-\Id\otimes\Id$, even in characteristic two. Thus the error rank is
$d(d-1)/2$. Between the extremes, consider $b=\sqrt m$. We will obtain
\[
 R(m,\sqrt m)=2^{(2+o(1))m^{3/4}}.
\]
The agreement fraction tends to one, while the number of products grows
more slowly than every fixed power of $d$.

\subsection{Three ways to pair four indices}

Write the input indices as $(\alpha,J)$ and the output indices as $(I,\beta)$.
Then $S_{I\beta,\alpha J}=\1_{I=J}\1_{\alpha=\beta}$.
Grouping $(I,\alpha)$ against $(J,\beta)$ turns each product into an
outer product. Conversely, reshaping any rank factorization on this cut
gives a sum of Kronecker products. The swap becomes a permutation matrix
on this cut. On the other cut $(I,\beta)\mid(\alpha,J)$ the rank is
ordinary matrix rank. Thus we seek a decomposition $S=P+Q$ with a width
bound on a different cut for each summand.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,
  dot/.style={circle,fill=ink,inner sep=1.65pt},
  hub/.style={rectangle,fill=ink,inner sep=2pt}]
\foreach \p/\name in {0/{Swap $S$},5/{Products $P$},10/{Error $Q$}}{
 \begin{scope}[xshift=\p cm]
  \draw[gray!50,thin,dashed] (-1.55,-.85) rectangle (1.55,.85);
  \node[dot,label=left:$I$] at (-1.55,.85) {};
  \node[dot,label=right:$\beta$] at (1.55,.85) {};
  \node[dot,label=left:$\alpha$] at (-1.55,-.85) {};
  \node[dot,label=right:$J$] at (1.55,-.85) {};
  \node[font=\small] at (0,-1.32) {\name};
 \end{scope}
}
\draw[ink] (-1.55,.85)--(1.55,-.85);
\draw[ink,preaction={draw=white,line width=3.5pt}] (-1.55,-.85)--(1.55,.85);
\begin{scope}[xshift=5cm]
 \foreach \s in {-1,1}{
  \draw[ink] (\s*1.55,.85)--(\s*.75,0) node[hub] {}--(\s*1.55,-.85);
 }
 \draw[ink,line width=1.25pt] (-.75,0)--node[above] {$r$} (.75,0);
\end{scope}
\begin{scope}[xshift=10cm]
 \foreach \s in {-1,1}{
  \draw[ink] (-1.55,\s*.85)--(0,\s*.48) node[hub] {}--(1.55,\s*.85);
 }
 \draw[ink,line width=1.25pt] (0,-.48)--node[right] {$q$} (0,.48);
\end{scope}
\end{tikzpicture}
\caption{The diagonals carry the two identity wires. A factorization of
$P$ joins the laboratories by an index of size $r$. A factorization of $Q$
joins inputs to outputs by an index of size $q=\rk Q$. Each outer wire has
dimension $d$. The two interior edges may have different lengths.}
\label{fig:cuts}
\end{figure}

All logarithms are base two unless denoted by $\ln$. For a geometric
border version let $\underline R(m,b)$ be the least $r$ such that $S$
belongs to the Zariski closure, over an algebraic closure of $k$, of the
sums $P+Q$ with these two cut ranks at most $r$ and $2^{2m-b}$. The caps
are fixed before taking the closure. Put
\[
 L=\log\max(1,R(m,b)),\quad
 \underline L=\log\max(1,\underline R(m,b)),\quad
 F=4mb-b^2.
\]

\begin{theorem}\label{thm:main}
Assume the Euclidean pricing rules of Section~\ref{sec:lower} for the
lower bound and the integral crossing input of Section~\ref{sec:cross}
for the upper bounds. Over every field, uniformly for $0\le b\le2m$,
\[
 \sqrt F-O(\sqrt m)\ \le\ \underline L\ \le\ L
 \ \le\ \min\bigl\{2m,\ \sqrt{F+O(m\log(m+2))}+O(\log(m+2))\bigr\}.
\]
For $0<b\le\sqrt m$ the construction gives the more precise estimate
\begin{equation}\label{eq:fixed}
 L^2\le 4mb+6m\log m+O(m).
\end{equation}
The upper bounds hold with integer factorizations reduced over $k$.
\end{theorem}

As $F\ge 2mb$, both log widths are $(1+o(1))\sqrt F$ whenever
$b/\log m\to\infty$. If also $b=o(m)$, this becomes $(2+o(1))\sqrt{mb}$.
The example $b=\sqrt m$ follows. The term $O(\sqrt m)$ in the lower bound
hides useful information at fixed $b$, which we retain in
Section~\ref{sec:lower}.

\subsection{Relation to earlier work}

Bulgaru \cite[\S2, p.~3]{bulgaru} defines $f_d^{(k)}(r)$ as the minimum
residual rank after subtracting $r$ products from the flip. In this notation
\[
 R(m,b)=\min\{r:f_d^{(k)}(r)\le d^2 2^{-b}\}.
\]
His aggregate cost in \cite[\S1]{bulgaru} charges both ranks of every
summand. The residual formulation allows one designated cut for each
of two summands. A related real decomposition into partial swaps and a
low-rank remainder appears in Vassilevska Williams and Zamir
\cite[Lemma~3.3 and \S4]{vz}.

The crossing construction goes back to Claude \cite[Appendix~B]{claude}
and the integral construction of Khoruzhii \cite{khor}, as explained in
\cite[p.~16]{geometry}. OpenAI's shifted crossing theorem
\cite[Theorem~4.1]{geometry} gives the two exponential rates for fixed
interior shifts. Its $o(m)$ errors can exceed the saving $b$ when one
width approaches $d^2$. Pokutta \cite[Theorem~1]{pokutta} removes a mode
coordinate when both alphabets occupy exact energy levels. We retain
cumulative alphabets and use a shift depending on one external energy.

The treatment of the error by a separate network and the passage to
closure are inspired by \cite[Lemmas~2.12 and 2.21]{tate}. The former
concerns products of block and local operations and permits extra
registers. We optimize the placement for two unrestricted rank
factorizations of the bare swap. The argument uses no arithmetic
conjecture. Our focus is the dependence on $b$ up to the boundary,
without a priority claim for the fixed-rate tradeoff.

\section{Two interior edges in a rectangle}\label{sec:lower}

We state the needed consequences of the Euclidean prices of
\cite[Theorem~1.1, pp.~1--2, and \S\S2.1--2.2, pp.~7--9]{geometry}.
Over the algebraic closure, a tensor with indices placed at points of
the plane has a price $\mathcal H$. It is additive under tensor products
grouped by site and cannot increase under local linear maps or contractions.
An identity wire of dimension $n$ between $x$ and $y$ has price
$\|x-y\|_2\log n$. Inserting trivial factors at unused sites preserves
price. A nonzero scalar can be applied or undone at any terminal.
The zero tensor has price $-\infty$. For a common output set $T$ of
positive diameter, \cite[eq.~(2.3)]{geometry} gives
\begin{equation}\label{eq:sum}
 \mathcal H\Big(\sum_{i=1}^N X_i\Big)
 \le \max_i\mathcal H(X_i)+W(T)\log N,\qquad
 W(T)=\sqrt{2\pi}\,\E\max_{x\in T}\langle G,x\rangle
\end{equation}
for a standard Gaussian vector $G$ in the plane. Only the output sites
enter $W(T)$, even when the constructions use different auxiliary sites.

\begin{lemma}\label{lem:closure}
A price bound $\mathcal H(X)\le C$ for all $X$ in a family on fixed
finite-dimensional output spaces also holds on its Zariski closure.
\end{lemma}
\begin{proof}
We give the span argument of \cite[pp.~15--16]{tate}. Let $D$ be the
dimension of the ambient tensor space. For $n\ge1$ the preimage of the
linear span of the family's $n$th tensor powers under $X\mapsto X^{\otimes n}$
is Zariski closed by polynomiality. This span has dimension at most
$\binom{n+D-1}{D-1}$ by grouping coordinate monomials of degree $n$.
No division by $n!$ is needed. For a nonzero $X$ in the closure, write
$X^{\otimes n}$ in a basis chosen from the family's powers. Put each
coefficient at one site and apply \eqref{eq:sum} to obtain
\[
 n\mathcal H(X)\le nC+W(T)\log\binom{n+D-1}{D-1}.
\]
Divide by $n$ and take $n\to\infty$ at fixed $D$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
Place the terminals as in Figure~\ref{fig:cuts}, at $(\pm s,\pm c)$ with
$s,c>0$ and $s^2+c^2=1$. Each diagonal has length two, so the price of
$S$ is $4m$. The Gaussian maximum for the terminal set is
$s|G_1|+c|G_2|$, whence $W(T)=2(s+c)\le2\sqrt2$.

Fix candidate widths $r$ and $2^{2m-b}$ and put $a=\log\max(1,r)$,
$v=2m-b$. For $P$ group sites by the first coordinate and use $(z,w)=(s,a)$.
For $Q$ group by the second and use $(z,w)=(c,v)$. On each branch
place the two interior vertices at $\pm t$ along the grouping axis.
Each vertex contracts its two external wires and the shared internal
index against the corresponding factor of the rank decomposition.
The four external wires have equal length. For $0<t\le1/2$ the price is
bounded by
\begin{align}
 4m\sqrt{1-2tz+t^2}+2tw
 &\le 4m-2t(2mz-w)+4mt^2(1-z^2).\label{eq:price}
\end{align}
Indeed the root is at most $1-tz+t^2(1-z^2)/(2(1-tz))$ by concavity,
and $1-tz\ge1/2$. The factor $1-z^2$ will be small for the error term.

For $b\ge256$ set
\[
 c=1-\frac{b-8\sqrt b}{2m},\qquad s=\sqrt{1-c^2}.
\]
Here $m\ge128$ and $0<c<1$. On $Q$ take $t=1/\sqrt b$. Since
$2mc-v=8\sqrt b$ and $ms^2\le b$, \eqref{eq:price} gives at most
$4m-16+4=4m-12$. If $a\le 2ms-8\sqrt m$, take $t=1/\sqrt m$ on $P$.
The same upper bound follows from $c^2\le1$. We may omit a zero branch.
By \eqref{eq:sum} and Lemma~\ref{lem:closure} all sums and their limits
would cost at most $4m-12+2\sqrt2<4m$, excluding $S$. Thus
\begin{equation}\label{eq:direct}
 \underline L>2ms-8\sqrt m,\qquad
 2ms=\sqrt{4m(b-8\sqrt b)-(b-8\sqrt b)^2}.
\end{equation}
Rationalizing the difference gives
$\sqrt F-2ms\le32m\sqrt b/\sqrt F\le16\sqrt{2m}$.
For $b<256$ use $\sqrt F\le32\sqrt m$ and $\underline L\ge0$.
Finally, extending scalars and taking closure can only lower the
minimum.
\end{proof}

\section{A finite crossing with one energy label}\label{sec:cross}

We use the integral construction in the proof of
\cite[Theorem~4.1, pp.~17--19]{geometry}. A state $I$ is a finite subset
of the nonnegative integers, with energy
\[
 e_I=\sum_{i\in I}(i+1/2),\qquad D(U)=\#\{I:e_I\le U\}.
\]
This count includes the vacuum for $U\ge0$ and is zero for $U<0$.
Fix integers $H,E\ge1$. Let $I,J$ range over nonempty states of energy
at most $H$ and $\alpha,\beta$ over all states of energy at most $E$.
We first work with two unequal wire dimensions $D(H)-1$ and $D(E)$.

\begin{proposition}\label{prop:finite}
For an integer $j$ set $U_\pm=E+H\pm j$. The tensor
$\1_{I=J}\1_{\alpha=\beta}$ has a decomposition into two terms with
integer factorizations on the cuts
$(I,\alpha)\mid(J,\beta)$ and $(I,\beta)\mid(J,\alpha)$, respectively.
Their widths are at most
\begin{equation}\label{eq:width}
 W_\pm=\sum_{g=1/2,1,\ldots,H}
 D\!\left(U_\pm-\frac{H-g}{2}\right),
\end{equation}
where the sum runs in steps of $1/2$.
\end{proposition}

The finite bound in \cite[pp.~18--19]{geometry} uses
$\operatorname{poly}(H+1)D(U_\pm)$ labels. We will keep just one
energy $g$ besides the intermediate state. A different coefficient
for each $g$ lowers \emph{both} intermediate cutoffs when $g<H$.

\subsection{The integral identity}

On the exterior algebra over $\mathbb Z$, let $c_r$ be left exterior
multiplication by generator $r$ and $a_r$ signed deletion. Basis states
use increasing order. Define
\[
 \psi(z)=\sum_{r\ge0}(c_rz^r+a_rz^{-r-1}),\qquad
 Y_I(z)={:}\prod_{i\in I}\partial_z^{(i)}\psi(z){:},\qquad
 \partial_z^{(i)}z^n=\binom ni z^{n-i}.
\]
For negative $n$ the binomial coefficient is the integer coefficient
of $v^i$ in $(1+v)^n$. The product uses increasing order. Normal ordering,
indicated by the paired dots, moves creations to the left of deletions
using only permutation signs. The coefficient of $z^a$ in $Y_I$
raises energy by $a+e_I$, as is seen separately on every creation and
deletion. Hence
\begin{equation}\label{eq:mode}
 (Y_I(z))_{\rho\sigma}=M_I(\rho,\sigma)z^{e_\rho-e_\sigma-e_I}
\end{equation}
for an integer $M_I(\rho,\sigma)$, with the entry zero if the exponent
is nonintegral. Every entry is finite because deletion modes belong to
the input and creation modes to the output.

Write $h=e_I$, $g=e_J$ and $\ell=h+g-1$. We assume the coefficientwise
normal ordering of \cite[pp.~17--18]{geometry}. For equal nonzero lengths
$p=|I|=|J|$ we use the identity of \cite[eq.~(4.1)]{geometry},
\begin{align}
 (z-w)^\ell\bigl(Y_I(z)Y_J(w)-(-1)^{|I||J|}Y_J(w)Y_I(z)\bigr)
 &= C_{IJ}\sum_{r\in\mathbb Z}z^{-r-1}w^r\,\Id,\label{eq:wick}\\
 C_{IJ}&=(-1)^{\binom p2+\sum_{i\in I}i}
       \det\left[\binom{i+k}i\right]_{i\in I,k\in J}.\nonumber
\end{align}
Set $C_{IJ}=0$ for unequal lengths.

\begin{lemma}\label{lem:parity}
Equation~\eqref{eq:wick} holds also for unequal lengths of the same parity.
\end{lemma}
\begin{proof}
In this case $\ell$ is a nonnegative integer. In the normal ordering of
the first product, a contracted pair $i,k$ contributes the expansion in
$w/z$ of
\[
 \frac{(-1)^i\binom{i+k}i}{(z-w)^{i+k+1}}.
\]
This is the divided derivative of the contraction $1/(z-w)$ from the
two elementary fields. Each partial matching gives the product of these
kernels and the normal product of the unmatched fields. The sign comes
from listing pairs first, in first-block then second-block order within
each pair, and leaving unmatched fields in their original order.
The reverse expansion in $z/w$ has the block permutation sign
$(-1)^{|I||J|}$. Reversing each pair changes both its permutation sign
and its rational kernel sign, since
$(-1)^k/(w-z)^{i+k+1}=(-1)^{i+1}/(z-w)^{i+k+1}$.

Each pair uses pole order equal to the sum of its two energies.
At least two fields are unmatched, even when all unmatched fields lie
in one block. Their energy is at least one, so every pole order is at
most $\ell$. Multiplying by $(z-w)^\ell$ makes the two expansions equal,
and their signed difference is zero.

For completeness, one may truncate the modes before normal ordering.
Given a matrix entry and a monomial, the initial field block to act
fixes the intermediate energy by \eqref{eq:mode}, leaving finitely many
states. On the expanded side the unmatched normal product between
specified states is a Laurent polynomial. For each of its monomials
the remaining $w$-power bounds every contracted mode in the first
expansion, since creation in mode $r$ differentiated $k$ times has
power $r-k\ge0$ when nonzero. The reverse expansion uses the $z$-power.
Thus all coefficients stabilize, as in \cite[p.~18]{geometry}.
\end{proof}

\subsection{Absorbing the multiplier index}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
On opposite parities set both terms to zero. Otherwise fix $g=e_J$ and put
\[
 x=(H-g)/2,\qquad s=j+\lfloor x\rfloor.
\]
Between $\alpha,\beta$ extract from \eqref{eq:wick} the coefficient
\begin{equation}\label{eq:extract}
 [z^{-s-1}w^{s+e_\alpha-e_\beta}].
\end{equation}
If $e_\alpha-e_\beta$ is nonintegral both products vanish by
\eqref{eq:mode}, as does the right side. In all other cases the right side
gives $C_{IJ}\1_{\alpha=\beta}$.

Write $q_\ell(a)=(-1)^a\binom\ell a$ for integers $0\le a\le\ell$
and zero otherwise. Insert a state $\gamma$ of energy $u$ in each
product and take the multiplier monomial $q_\ell(a)z^{\ell-a}w^a$.
The two $z$-powers before multiplication are $e_\alpha-u-h$ and
$u-e_\beta-h$. Thus the required indices are
\[
 a_+=e_\alpha+s+g-u,\qquad a_-=u-e_\beta+s+g.
\]
Total degree is $e_\alpha-e_\beta-1$, forcing the $w$-power in
\eqref{eq:extract}. With $(g,\gamma)$ shared, the two contributions
are the products
\begin{align*}
 &\big[q_\ell(a_+) M_I(\alpha,\gamma)\big]\,
   \big[\1_{e_J=g}M_J(\gamma,\beta)\big],\\
 &\big[-(-1)^{|I||J|}q_\ell(a_-)M_I(\gamma,\beta)\big]\,
   \big[\1_{e_J=g}M_J(\alpha,\gamma)\big].
\end{align*}
In the left factors use $2g\bmod2$ for the parity of $|J|$ and set the
factor to zero on parity mismatch before forming $\ell$. A nonzero pair
of entries of $M$ forces integral $e_\alpha-e_\beta$. Thus there is no
joint test on $\alpha,\beta$ and no extra label for $a$. The bounds
on $a$ give
\[
 \begin{array}{ll}
 a_+\ge0 &\Longrightarrow\ u\le E+s+g\le U_+-x,\\
 a_-\le\ell &\Longrightarrow\ u\le E+h-s-1\le U_--x .
 \end{array}
\]
Summing over the allowed states proves \eqref{eq:width} for
$C_{IJ}\1_{\alpha=\beta}$.

To replace $C$ by the identity, use the Pascal argument of
\cite[p.~19]{geometry}. For $P_{it}=\binom it$ on indices from zero
through the largest mode under consideration, Vandermonde's identity
gives $(PP^\top)_{ik}=\binom{i+k}i$. A minor of $P$ vanishes unless
the increasing list of columns is componentwise at most the increasing
list of rows, by lower triangularity. Hence Cauchy--Binet for the
$p$-rowed minors discards no nonzero terms upon restricting the
intermediate lists to energy at most $H$. The matrix of these minors
on that downset is unit lower triangular in lexicographic order.
Each block of $C$ is therefore the product of such a matrix with its
transpose, up to row signs. Its inverse is integral. Applying $C^{-1}$
at $I$ alone preserves both factorizations and gives the required
identity tensor.
\end{proof}

\section{Counting the labels}\label{sec:count}

Define
\[
 A=\int_0^\infty\ln(1+e^{-x})\,dx,\qquad
 \kappa=\frac{2\sqrt A}{\ln 2},\qquad X_U=\kappa\sqrt U\quad(U\ge0).
\]
The cumulative estimate below is also the distinct-odd-parts estimate
recorded in \cite[\S1.1, eq.~(4)]{pokutta}. We include a short proof
because the factor multiplying the exponential determines the loss
near the endpoint.

\begin{lemma}\label{lem:count}
As $U\to\infty$,
\begin{equation}\label{eq:count}
 \log D(U)=X_U-\tfrac12\log X_U+O(1).
\end{equation}
For $U=U_\pm\ge1$ the corresponding width in \eqref{eq:width}
satisfies $W_\pm=O(\sqrt U\,D(U))$. If $H\ge\sqrt U$, the count
$W_\pm$ is also $\Omega(\sqrt U\,D(U))$.
\end{lemma}
\begin{proof}
Set $\lambda=\sqrt{A/U}$. Give each level $u=i+1/2$ independent
occupation $\xi_u\in\{0,1\}$ with probability
$\Pr(\xi_u=1)=1/(1+e^{\lambda u})$. For the total energy
$V=\sum_u u\xi_u$ and $Z=\prod_u(1+e^{-\lambda u})$ we have
\[
 \ln Z=A/\lambda+O(1),\qquad
 \E V=U+O(\lambda^{-1}),\qquad
 \sigma^2=\V V\asymp\lambda^{-3}.
\]
Indeed the midpoint sums with step $\lambda$ have rescaled integrands
$\ln(1+e^{-x})$, $x/(1+e^x)$ and $x^2e^x/(1+e^x)^2$.
After multiplication by the step the sum errors are $O(\lambda)$,
by bounding oscillations using the integrable first derivatives.
The second integral equals $A$ by parts and the third is positive.

The sum of the third absolute centered moments of the summands
is $O(\sum_u u^3 e^{-\lambda u})=O(\lambda^{-4})$. After division
by $\sigma^3$ the independent-summand Berry--Esseen inequality
\cite[Theorem~0.1]{berry} gives uniform error $O(\sqrt\lambda)$
against the standard normal distribution function for
$(V-\E V)/\sigma$. Apply the inequality to finite truncations first.
Their energies increase to $V$, so probabilities below a fixed weak
threshold converge even at atoms. The moment sums converge too.

Every interval of length $1/\lambda$ has mass $O(\sqrt\lambda)$ by
the bounded normal density. On $[U-C/\lambda,U]$ the standardized
endpoints approach zero for each fixed $C$. Its normal mass is at
least $c C\sqrt\lambda$ for an absolute $c>0$ and sufficiently small
$\lambda$. Choosing $C$ large first beats the two distribution-function
errors, giving mass $\Omega(\sqrt\lambda)$.
Since each state of energy $v$ has probability $e^{-\lambda v}/Z$,
\[
 D(U)=Ze^{\lambda U}\,
 \E\big[e^{-\lambda(U-V)}\1_{V\le U}\big].
\]
The expectation is at least a constant times $\sqrt\lambda$ by the
last interval, with weight at least $e^{-C}$. For the upper bound split
into $k\le\lambda(U-V)<k+1$ for integers $k\ge0$. The mass bounds
sum with weights $e^{-k}$ to $O(\sqrt\lambda)$. This proves
\eqref{eq:count}.

Finally, setting $k=2(H-g)$ in \eqref{eq:width} gives
\[
 W_\pm=\sum_{k=0}^{2H-1} D(U-k/4)\le\sum_{k\ge0} D(U-k/4).
\]
While $U-k/4\ge U/2$, equation~\eqref{eq:count} bounds the ratio
to $D(U)$ by $O(\exp(-c'k/\sqrt U))$ for some $c'>0$. The remaining
nonzero summands cost at most $O(U)D(U/2)$. When $H\ge\sqrt U$,
the first $\lfloor\sqrt U\rfloor$ terms in the finite sum each have
size $\Omega(D(U))$, proving the reverse estimate for the label count.
\end{proof}

\section{The error budget and its endpoint}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:main}]
Take $E=H$ and $j=2H-V$ for an integer cutoff $V$ to be chosen.
Then $U_-=V$ and $U_+=4H-V$. Whenever $D(H)-1\ge d$, restrict each
identity wire at both ends to $d$ matching coordinates. With $(I,\beta)$
as outputs and $(\alpha,J)$ as inputs, the minus term bounds the error
rank and the plus term bounds the number of Kronecker products. The
integer factors survive reduction to every field. Independently,
$S=\sum_{i,j=1}^d E_{ij}\otimes E_{ji}$ in matrix units gives $L\le2m$.

Let $v=2m-b$ and $p=\log(m+2)$. First choose
\[
 H=\left\lceil\left(\frac{m+C_1p}{\kappa}\right)^2\right\rceil .
\]
For a sufficiently large absolute $C_1$, Lemma~\ref{lem:count}
ensures $D(H)-1\ge d$. When $v\ge C_2p$ set
\[
 V=\left\lfloor\left(\frac{v-C_2p}{\kappa}\right)^2\right\rfloor .
\]
Here $0\le V\le4H$. For $V\ge1$ the same lemma gives
$\log W_-\le X_V+\tfrac12\log X_V+O(1)$, so $W_-\le2^v$
for $C_2$ sufficiently large. For $V=0$ the sum has only the vacuum
at $g=H$. The other cutoff satisfies
\[
 X_{4H-V}^2=4X_H^2-X_V^2
 =4m^2-v^2+O(mp)=F+O(mp).
\]
The plus width costs at most $X_{4H-V}+O(p)$ bits. If $v<C_2p$,
the exact expansion suffices since $v^2=O(p^2)=O(mp)$.

For the more precise estimate suppose $0<b\le\sqrt m$.
Choose $H$ by rounding up and $V$ by rounding down the inverse of $X$
at the respective values
\[
 m+\tfrac12\log m+C_3,\qquad
 2m-b-\tfrac12\log m-C_4 .
\]
For large $m$ the rounded values of $X_H,X_V$ differ from these targets
by $O(1/m)$. Fixed large $C_3,C_4$ suffice for both
$D(H)-1\ge d$ and $W_-\le2^{2m-b}$ by Lemma~\ref{lem:count}.
Expanding and using $(b+\log m)^2=O(m)$ gives
\[
 X_{4H-V}^2=4X_H^2-X_V^2=4mb+6m\log m+O(m).
\]
The additional $O(\log m)$ bits when estimating $\log W_+$ cost
$o(m)$ after squaring, since $X_{4H-V}=O(m^{3/4})$. Enlarging constants
for bounded $m$ gives \eqref{eq:fixed}.
\end{proof}

\subsection{What can be saved by sharing labels?}

For $b=256$, equation~\eqref{eq:direct} yields
$\underline L\ge(16\sqrt2-8+o(1))\sqrt m$.
The upper estimate is still $O(\sqrt{m\log m})$. To isolate one source
of the gap, suppose we could discard every extra label and charge just
one cumulative count on each cut.

\begin{proposition}\label{prop:limit}
Let $0<b\le\sqrt m$ and allow separate cutoffs $E,H$ with
$D(H)-1,D(E)\ge 2^m$. For $U_++U_-=2(E+H)$, suppose that
$D(U_-)\le 2^{2m-b}$. Then
\[
 \log^2 D(U_+)\ge 4mb+2m\log m-O(m).
\]
The coefficient of $m\log m$ is attained up to $O(m)$ in this
hypothetical accounting.
\end{proposition}
\begin{proof}
By monotonicity and \eqref{eq:count},
$X_E,X_H\ge m+\tfrac12\log m-O(1)$.
For $U_-\ge0$ the budget gives $X_{U_-}\le 2m-b+\tfrac12\log m+O(1)$.
Consequently
\[
 X_{U_+}^2=2X_E^2+2X_H^2-X_{U_-}^2
 \ge 4mb+2m\log m-O(m).
\]
A negative $U_-$ only increases $U_+$. Apply \eqref{eq:count} at
the lower threshold and use monotonicity, so that arbitrarily large
choices of $H,E$ cause no difficulty. Conversely take $E=H$ as in the
last part of the upper proof and choose $X_{U_-}$ by rounding down
in energy at $2m-b+\tfrac12\log m-C_5$. A large fixed $C_5$ ensures
the budget, and expansion gives the asserted value up to $O(m)$.
\end{proof}

The two coefficients can be read directly from the charge for the
large branch. With $E=H$ and $X_H=m+\tfrac12\log m+O(1)$, write
$X_V=2m-b-\eta\log m+O(1)$ for fixed $\eta$. Then
\[
 4X_H^2-X_V^2=4mb+(4+4\eta)m\log m+O(m).
\]
The $4$ comes from covering the two external alphabets. In the actual
construction $W_-=\Theta(\sqrt V\,D(V))$ by Lemma~\ref{lem:count}.
Its logarithm is $X_V+\tfrac12\log m+O(1)$, so one takes $\eta=1/2$.
Charging $D(V)$ alone changes the sign of the half-log term and permits
$\eta=-1/2$. Thus sharing the entire energy label would reduce the
coefficient from six to two.

Near the smallest admissible $H=E$ we have
$D(4H-O(m))/D(H)^2=\Theta(\sqrt m)$ by \eqref{eq:count}.
Thus at fixed $b$ even a single cumulative count on the large branch
would need a saving of order $\sqrt m$ to reach an $O(\sqrt m)$
log width by this allocation. Proposition~\ref{prop:limit} constrains
the counting argument alone. The actual rank could be lower if many
states are unreachable or their contributions are linearly dependent.
A different allocation of external states could also bypass the estimate.

\disclosure

\end{document}